\documentclass[11pt,a4paper]{article}
\usepackage[margin=30mm,headheight=14pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{xcolor}
\definecolor{ink}{RGB}{26,64,100}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink]{hyperref}
\hypersetup{pdftitle={Weak hyperbolicity and compact leafwise attractors},
 pdfauthor={Nuutti Kuosa},pdfsubject={Foliations and holonomy},
 pdfkeywords={weak hyperbolicity, foliations, transverse conformality, attractors}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}

\newcommand{\F}{\mathcal F}

\newcommand{\R}{\mathbb R}
\newcommand{\dd}{d_{\F}}
\newcommand{\grad}{\nabla_{\F}}

\title{Weak hyperbolicity and compact\\leafwise attractors}
\author{Nuutti Kuosa}
\date{}

\begin{document}
\maketitle

\begin{abstract}
We ask whether one can choose a Riemannian metric so that no proper
compact invariant subset of a leaf attracts a neighborhood in that leaf. For a weakly
hyperbolic foliation with a holonomy-invariant transverse conformal
class on a closed manifold, we construct such a metric for the
infinitesimal contraction field, keeping any prescribed leafwise
metric. This includes every weakly hyperbolic foliation of
codimension one. The field preserves leafwise volume on compact leaves.
On the other leaves its divergence is positive for a smooth density
that may grow near the compact leaves. The proof uses the logarithmic
separation of nearby plaques, a local correction of the normal metric
and a separation argument for measures. Without transverse conformality,
for every positive leaf dimension and every codimension at least two
we give weakly hyperbolic suspensions
with a fixed dense union of leaves on each of which every metric
produces a proper compact attractor for the transverse volume
contraction field. A choice of metric still eliminates all attracting
equilibria in these examples.
\end{abstract}

\section{Attraction inside a leaf}

Question D.1.1 of Bonatti, Langevin and Possani in
\cite{Langevin}, repeated by Hurder \cite[Problem~4.4]{Hurder},
asks whether weak hyperbolicity permits a change of metric eliminating
sinks of the infinitesimal contraction field. The question leaves
the word \emph{sink} undefined. The motivating holomorphic example
discusses attracting singular points \cite[\S IV(ii), p.~134]{BLM}. In the companion paper \cite{KuosaI}
we eliminate attracting equilibria without a hyperbolicity assumption.
That construction allows open sets of equilibria. The example
in \cite[Remark~7]{KuosaI} illustrates why the distinction matters.
A smooth function on a circle can be constant on two
closed arcs, with strictly positive derivative on one intervening
arc and strictly negative derivative on the other. Its gradient has
no attracting equilibrium, yet its upper plateau attracts a
neighborhood. Here we ask for the exclusion of compact attracting
sets, including sets of positive volume. We treat this as a
strengthening of the attracting-equilibrium condition.

Let $M$ be a closed smooth manifold with a smooth regular foliation
$\F$ of dimension $d\ge1$ and codimension $q\ge1$. We use smooth
metrics throughout. An ambient metric induces a leafwise metric $b$
and a quotient metric $G$ on $Q=TM/T\F$. In a foliated chart
$(p,t)$ with plaques $t=\mathrm{constant}$, let $\rho$ be the
normal volume density in the frame given by $dt$. Put
\begin{equation}\label{eq:field}
 \rho=\sqrt{\det G},\qquad
 P=-\frac1q\log\rho,\qquad X=\grad P ,
\end{equation}
where $\grad$ is the gradient in $b$ along the leaves. Changes of
transverse coordinates add a function constant along plaques to $P$,
so the field $X$ is intrinsic. It measures the infinitesimal
decrease of logarithmic normal volume under linear holonomy,
normalized by $q$. If $G$ belongs to a conformal class preserved by
linear holonomy, every transported normal vector has the same
logarithmic length derivative along a given path. Its negative is
the pairing of $X$ with the path velocity. This includes codimension
one. Without conformality, \eqref{eq:field} specifies the particular
field we study.

Let $\Phi_\tau$ be the flow of $X$. It is complete by compactness
and preserves each leaf. A \emph{compact leafwise attractor} in this
paper is a nonempty proper compact subset $K$ of a leaf $L$, invariant
under the flow in the sense that $\Phi_\tau(K)=K$ for every $\tau\in\R$,
with an open neighborhood $V$ of $K$ in $L$ such that
for every $x\in V$ and every neighborhood $O$ of $K$ in $L$,
$\Phi_\tau x\in O$ for all sufficiently large $\tau$. The time may
depend on $x$ and $O$. All these topological conditions refer to the
intrinsic leaf topology. We exclude the whole leaf from the definition
since otherwise every compact leaf would qualify.

\subsection{Results}

Weak hyperbolicity refers to the logarithmic separation condition
\eqref{eq:weak} below, using both directions of local projection.
The starting metric in that condition need not be the metric used
to define the final field.

\begin{theorem}\label{th:main2}
Suppose $\F$ is weakly hyperbolic for some smooth Riemannian metric
and linear holonomy preserves a smooth conformal class on $Q$.
For any prescribed smooth leafwise metric $b$ there is an ambient
metric inducing $b$ and a quotient metric in the given class such
that $X$ has no compact leafwise attractor on any leaf.
\end{theorem}

In codimension one every linear holonomy map preserves the unique
conformal class on the normal line, even without transverse
orientability. Thus Theorem~\ref{th:main2} gives an affirmative answer
to the compact-attractor version of Question D.1.1 in codimension one,
with weak hyperbolicity formalized by \eqref{eq:weak}. In particular
the field has no attracting equilibrium, degenerate or otherwise.
The hypotheses of Theorem~\ref{th:main2} force $d\ge2$, as we show
after Lemma~\ref{lem:wt-returns}.

We prove more. There are finitely many compact leaves. On them
$X$ has zero divergence for the density of $b$. On their complement
it has positive divergence for a single smooth positive density
along the leaves. This density need not extend across the compact
leaves. The metric itself is smooth everywhere.

The distinction between length and volume becomes decisive outside
the conformal setting. In Theorem~\ref{th:counter}, for every
$d\ge1$ and $q\ge2$ we construct a foliation weakly hyperbolic for
every metric. A countable family of leaves with dense union is fixed
in advance. On each of them every metric gives $X$ a compact
attractor. The attractor may depend on the metric. In the same
example a particular metric eliminates attracting equilibria
altogether, whereas a residual set of metrics produces hyperbolic
sinks on every leaf in the family.

The counterexample rules out a general extension to the volume field
in higher codimension. Some nonconformal actions still admit the
desired metric. In \cite{KuosaIII} we prove this for weakly hyperbolic
suspensions with real projective plane fiber and projective holonomy,
choosing the leafwise metric by lifting a metric from the base.
The field there agrees with \eqref{eq:field}, with the factor $1/q$
placed outside the gradient. Neither companion result is needed in
the proofs below.

\subsection{The role of the density}

Deroin and Kleptsyn \cite[Remark~3.3, p.~22]{DK} use expansion of
leafwise volume under a gradient flow in an argument for transverse
invariance. Their gradient points toward transverse expansion.
Our sign in \eqref{eq:field} corresponds to transverse contraction.
We use only the leafwise volume comparison, here on an individual
leaf with a possibly weighted density. The elementary argument below
allows infinite total volume and pointwise attraction.

\begin{lemma}\label{lem:volume}
Let $L$ be a connected manifold with a complete smooth vector field
$X$. If a smooth positive density $\nu$ on $L$ satisfies
$\operatorname{div}_{\nu}X\ge0$, then $X$ has no nonempty proper
compact invariant subset attracting a neighborhood in $L$.
\end{lemma}

\begin{proof}
Suppose $K$ attracts an open neighborhood $V$. Since $L$ is connected
and $K$ is proper and closed, $V\setminus K$ contains a compact ball
$B$ of positive volume. Take an open neighborhood $O$ of $K$ with
$\nu(O\setminus K)<\nu(B)/2$ by regularity and compactness.
For positive integers $n$, put
$B_n=\{x\in B:\Phi_n x\in O\}$. By dominated convergence
$\nu(B_n)\to\nu(B)$. Invariance and invertibility imply
$\Phi_n B_n\subset O\setminus K$. The Jacobian of the flow with
respect to $\nu$ is at least one, since its logarithmic derivative
is $\operatorname{div}_\nu X$ along the flow. Thus
$\nu(B_n)\le\nu(O\setminus K)$, a contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:main2} assuming
Theorems~\ref{th:return} and~\ref{th:weight}]
Theorem~\ref{th:return} gives access from every leaf to a contracting
holonomy map of a transverse disk. Theorem~\ref{th:weight} uses
these returns to construct a single metric and the indicated
densities. Apply Lemma~\ref{lem:volume} separately on each leaf.
\end{proof}

\subsection{Relation to earlier work}

For transversely conformal foliations without a nonzero invariant
transverse measure, the unweighted inequality
\(\operatorname{div}_b X>0\) follows from results of Deroin and
Kleptsyn. To see the strict inequality, write
\(\Delta=\operatorname{div}_b\grad\) and start with any normal
metric in the conformal class. By \cite[Theorems~A and~B and
Lemma~3.1]{DK}, the minimum of \(\int\Delta P\,d\mu\) over harmonic
probabilities is positive. Indeed it is attained at an extreme
probability, whose support contains a minimal set. The argument
in the proof of Lemma~\ref{lem:wt-sign} below applies with no
support restriction, since no minimal set carries a nonzero
invariant transverse measure. Choose \(c>0\) strictly below this
minimum and apply \cite[Lemma~3.4]{DK} to \(\Delta P-c\).
The uniform lower limit there gives a smooth function \(\psi\)
with \(\Delta P-\Delta\psi\ge c/2\) everywhere. Replacing \(G\)
by \(e^{2\psi}G\) replaces \(P\) by \(P-\psi\), as required.

See also Canales Gonz\'alez
\cite[Lemma~3.3 and Theorem~3.4]{CG} for foliations by Riemann surfaces
on three-manifolds, and Zung \cite[Proposition~7]{Zung} for a construction
by diffusion in codimension one. A compact leaf supports an invariant
transverse measure and prevents strict positivity on that leaf by the
divergence theorem. We keep the compact leaves, make the field divergence
free on them, and obtain strict positivity off them using a density that
can grow without bound near them. When there are no compact leaves,
Theorem~\ref{th:weight} recovers the unweighted case. The part that
requires the weight is the construction in the presence of compact
leaves.

Several ingredients of the return argument have precedents in
codimension one. Inaba and Tsuchiya \cite[Corollary~2.6]{IT}
proved that an expansive codimension-one foliation on a closed
manifold has a resilient leaf. For distortion estimates in circle dynamics see
Deroin, Kleptsyn and Navas \cite[Proposition~2.4 in the preprint]{DKN}.
For contracting returns from transverse expansion see Hurder and
Langevin \cite[Propositions~5.3 and~5.8]{HL}. Finiteness of compact
leaves for expansive codimension-one foliations is already known
\cite[Theorem~A]{CRH}. Our argument relates the two directed
projections in \eqref{eq:weak} to the conformal multiplier in
arbitrary codimension and supplies access to a contracting disk
from every leaf.

The key issue is to obtain a strict inequality right up to a
deleted compact leaf with a metric that extends smoothly across it.
We solve two elliptic equations on the compact leaf to control the
first two terms in a transverse expansion. The quadratic correction
also supplies a test function that forces a measure obstructing the desired inequality to vanish near the compact leaf. We can then use ordinary
harmonic measures away from the support of the weight change.

The counterexample uses a different mechanism. An additive cocycle
along a heteroclinic orbit can tend to minus infinity in both time
directions, as in Zhang \cite[proof of Theorem~3.2]{Zhang}. Here the
cocycle comes from the transverse Jacobian of a single suspension
with uniform logarithmic separation. A change of metric adds only
a bounded term to the potential, so the resulting compact attractors
cannot all be removed.

\section{Weak hyperbolicity and contracting returns}

Let $\F$ be a smooth foliation of dimension $d\geq 1$ and
codimension $q\geq 1$ on a closed manifold $M$. In the definition of
weak hyperbolicity, $g$ is a smooth ambient Riemannian metric.
Its restriction to $T\F$ need not be the prescribed leaf metric $b$.

\subsection{The two projections}

The path comparisons in \cite[\S D.1]{Langevin} and
\cite[Problem~4.4]{Hurder} motivate the following convention. We use
local nearest-point projection as in \cite[\S2, p.~231]{LR}. The
continuation of the branch and the stopping rule below specify our
precise version of the separation hypothesis. We do not assert
equivalence with every possible convention for local projection.
For nearby $x,y$ and a rectifiable leafwise path $z$ starting at $x$,
project $z(0)$ to the local plaque of $y$ by the shortest local
$g$-normal segment to that plaque. Continue the projected point $w$
along $z$ by the same rule, using the plaque through the previous
projection at each change of box. This construction selects a branch
even when the target leaf returns to the same box. In general
$w(0)\ne y$.

Here are the uniformity details. Write $(p,t)$ for box coordinates,
$T(p,t)=t$ and $P_s(z)$ for the local nearest point on $T=s$.
The map
\[
 (w,\xi)\longmapsto(\exp_w^g\xi,T(w)),
 \qquad \xi\perp_g T_w\F ,
\]
has invertible differential at $(w,0)$ since $dT$ restricts to an
isomorphism on the normal space. Thus $P_s(z)$ is smooth near
$s=T(z)$ by the tubular neighborhood construction with parameter $s$.
Use finitely many inner boxes covering $M$ with closures inside larger
boxes. Cover the compact intersection of two inner closures by finitely
many neighborhoods on each of which the two plaque labels are related
by a single local diffeomorphism. Shrinking these neighborhoods while
retaining the cover gives a common margin for the short normal
segments. Uniqueness of the local inverse then identifies the
projections on overlaps. Consequently there is a uniform $r_0>0$
such that continuation is possible as long as $\delta=d_g(z,w)<r_0$.
Indeed on each of finitely many subarcs lying in inner boxes the target
label $s$ is constant and $w=P_s(z)$. Choose $r_0$ strictly inside the
range of these constructions and below the injectivity radius of
$(M,g)$. Stop at the first time $\delta=r_0$.

For $R\geq 0$ put
\[
 D_R^g(x,y)=\sup_{\substack{z(0)=x\\ \ell_g(z)\leq R}}
             \ \sup_u d_g(z(u),w(u)),\qquad
 d_R^g(x,y)=\max\{D_R^g(x,y),D_R^g(y,x)\},
\]
where the supremum is over rectifiable leafwise paths and $u$ runs
up to and including the stopping time or the end of
the path, whichever comes first. In particular $d_0^g$ is the larger
of the two initial projection distances. We call $\F$ \emph{weakly
hyperbolic} for $g$ if there exist $a>0$, $0<\varepsilon<r_0$ and
$0<\varepsilon_1<r_0$ small enough that pairs at distance less than
$\varepsilon_1$ lie in a common inner box with both initial
projections defined, and such that
\begin{equation}\label{eq:weak}
 d_g(x,y)<\varepsilon_1,\quad d_0^g(x,y)>0,\quad
 R\geq a\log\frac{\varepsilon}{d_0^g(x,y)}
 \quad\Longrightarrow\quad d_R^g(x,y)\geq\varepsilon .
\end{equation}
The restriction $d_0^g>0$ excludes pairs on the same local plaque.
Both directed initial distances are uniformly comparable to
$|T(x)-T(y)|$ by the bounded differential of the label and comparison
with the point on the target plaque having the source leaf coordinates.
Stopping does not affect a threshold below $r_0$. One may decrease a
threshold $\varepsilon$ to any $\eta\in(0,\varepsilon)$ by doubling
$a$ and taking $\varepsilon_1$ small enough that
$d_0^g\leq d_g<\eta^2/\varepsilon$, where the first inequality
uses the nearest-point property in both directions. Indeed
$2\log(\eta/d_0^g)\geq\log(\varepsilon/d_0^g)$ then.

\subsection{From separation to linear expansion}

Suppose that linear holonomy preserves the conformal class of a
smooth metric $G$ on $Q=TM/T\F$. Denote the length multiplier of
linear holonomy along a leafwise path $\gamma$ by $J(\gamma)$.
Using $dT$ to identify $Q$ with $\R^q$ in a box, write
\[
 G(p,t)=e^{-2F(p,t)}H(t),\qquad \det H(t)=1 .
\]
Indeed plaque holonomy is the identity in these coordinates, so the
determinant-normalized matrix is constant along plaques. A change of
transverse coordinates adds a function of $t$ alone to $F$. Thus
$\alpha=\dd F$ is global and comparison of endpoint norms in successive
plaques gives
\[
 \log J(\gamma)=-\int_\gamma\alpha .
\]
These formulas hold for rectifiable paths by subdivision into plaques.
Joining successive subdivision points within the same plaques by
piecewise smooth paths also realizes the same holonomy germ.

\begin{lemma}\label{lem:projection}
Let $z$ be parametrized by $g$-arclength and $w$ its continued
projection, with $\delta(0)>0$. For the quotient map $\pi:TM\to Q$
set
\[
 B(u)=\left|\pi_{w(u)}\big((\exp_{w(u)}^g)^{-1}z(u)\big)\right|_G .
\]
There are uniform constants $0<r_1<r_0$ and $c,C>0$ such that,
as long as $\delta\le r_1$ throughout $[0,u]$, we have
$c\delta\leq B\leq C\delta$ and, for either $\gamma=z$ or $\gamma=w$,
\[
 \left|\log\frac{B(u)}{B(0)}
       -\log J(\gamma|_{[0,u]})\right|
 \leq C\int_0^u\delta(v)\,dv .
\]
\end{lemma}

\begin{proof}
The short inverse exponential vector is $g$-normal at $w$, which gives
the norm comparison by compactness. In a box put $s=T(w)$ and
$v=T(z)-s$. Both are constant along the subarc, and $v$ stays nonzero
since the label transitions are local diffeomorphisms. Write
$z=(p,s+v)$ and $w=P_s(z)$. We have $\delta\asymp |v|$ by the bounded
differential of $T$ and comparison with the point $(p,s)$. Taylor
expansion gives
\[
 U(p,s,v)=dT_w\big((\exp_w^g)^{-1}z\big)=v+E(p,s,v),
 \qquad |E|+|\partial_p E|\leq C|v|^2 .
\]
In fact $U(p,s,0)=0$ and $\partial_v U(p,s,0)$ is the identity,
since the variation of $w$ is tangent to $T=s$ and the differential
of the inverse exponential at the diagonal takes the difference of
the two variations. Both identities hold for every $p$, giving the
same order of remainder after differentiation in $p$.

Now $B=e^{-F(w)}|v+E|_{H(s)}$. Since $|\dot p|$ is bounded and
$|v+E|_{H(s)}$ is bounded below by a positive multiple of $|v|$,
\[
 \left|\frac{d}{du}\log B+\alpha_w(\dot w)\right|\leq C\delta
 \quad\text{almost everywhere}.
\]
With $s$ held fixed, $D_zP_s$ is the identity on plaque tangents
at $T(z)=s$. Smoothness therefore gives $|\dot w|_g\leq 1+C\delta$
and $|\alpha_w(\dot w)-\alpha_z(\dot z)|\leq C\delta$. Integrating
proves both estimates. The quantity $B$ is intrinsic, so there is no
error at a change of box.
\end{proof}

\begin{proposition}\label{prop:expansion}
Under the conformality assumption the following are equivalent.
\begin{enumerate}
\item $\F$ is weakly hyperbolic for some smooth ambient metric.
\item $\sup_{\gamma(0)=x} J(\gamma)=\infty$ for each $x\in M$.
\item From each $x\in M$ there is a leafwise path with $J(\gamma)>1$.
\item $\F$ is weakly hyperbolic for every smooth ambient metric.
\end{enumerate}
Here the paths are finite rectifiable leafwise paths.
\end{proposition}

Changing $G$ to $e^{2u}G$ adds the difference of the endpoint
values of $u$ to $\log J(\gamma)$. This is bounded on $M$, so
condition~(2), and by the proposition also~(3), is independent
of the representative of the conformal class.

\begin{proof}
Assume (1) for $g$ and suppose $J(\gamma)\leq A$ for all paths
starting at some $x$. Take a $g$-unit normal $n$ at $x$ and put
$y=\exp_x^g(hn)$ for small $h>0$. The projection from $y$ to the
plaque of $x$ lands at $x$ and has length $h$. The other initial
projection has length at most $h$ and is nonzero, so $d_0^g(x,y)=h$.
In the direction from $x$ take $\gamma=z$ in Lemma~\ref{lem:projection}.
In the direction from $y$ take $\gamma=w$. In both cases $\gamma$
starts at $x$, and hence
\[
 \delta(u)\leq K h\exp\left(C\int_0^u\delta(v)\,dv\right),
 \qquad K=CA/c\ge1 .
\]
Indeed $c\le C$ and the constant path gives $A\ge1$.
For $R=a\log(\varepsilon/h)$ a first crossing of $2Kh$ by time $R$
is impossible for small $h$, since $\exp(2CKhR)\to 1$. Taking
$2Kh<\min\{\varepsilon,r_1\}$ ensures continuation along every such
path in both directions. Thus $d_R^g(x,y)\leq 2Kh<\varepsilon$,
contradicting \eqref{eq:weak}. This proves (2), which implies (3).

Assume (3) and fix any $g$. There exist $L<\infty$ and $\lambda>1$
such that from every point one can follow a path of $g$-length at
most $L$ with $J\geq\lambda$. Indeed each expanding path can be
followed from nearby initial points in a fixed chain of boxes, using
short plaque paths to join successive local transversals. The
composition of the finitely many local holonomy maps is defined
on an open neighborhood of the initial transverse label. On a smaller
neighborhood the multipliers remain strictly above one and lengths
are uniformly bounded. A finite cover now suffices.

Choose $0<\varepsilon<r_1$ with $\mu=\lambda e^{-C\varepsilon L}>1$.
Start in the direction attaining the larger initial projection
distance $d_0^g>0$ and concatenate such expanding paths as $z$.
Until $\delta$ reaches $\varepsilon$, Lemma~\ref{lem:projection}
multiplies $B$ by at least $\mu$ on each complete piece. Thus
$N$ complete pieces below threshold would give
\[
 c d_0^g\mu^N\leq B\leq C\varepsilon .
\]
The threshold is reached within length
$L(1+\log(C\varepsilon/(c d_0^g))/\log\mu)$.
Since $d_0^g\leq d_g(x,y)$ we can take $\varepsilon_1$ small enough
that $\log(\varepsilon/d_0^g)\geq 1$ and absorb the additive constant
into $a$ in \eqref{eq:weak}. This proves (4), which implies (1).
\end{proof}

\subsection{Contracting returns}

\begin{theorem}\label{th:return}
Suppose $\F$ is transversely conformal and weakly hyperbolic for
some smooth ambient metric. From each $x\in M$ a leafwise path
reaches the interior of a closed transverse $q$-disk $I$ admitting
an injective holonomy map $h$ on a neighborhood of $I$ such that
\[
 h(I)\subset\operatorname{int} I,\qquad
 \operatorname{Lip}(h|_I)<1 .
\]
The transverse metric is induced by $G$ via projection to $Q$.
In particular $\inf_{\gamma(0)=x}J(\gamma)=0$ for every $x$.
\end{theorem}

\begin{proof}
Choose finitely many open transverse disks with smaller compact
subdisks whose interiors can be reached from any point of $M$ by
a plaque path of uniformly bounded length. Central transversals
of the larger boxes and a cover by inner boxes give such a family.
The multipliers of these short paths have a uniform positive lower
bound since $\alpha$ is bounded. Let $K$ be the disjoint union of
the compact subdisks.

From each $u\in K$, follow a path with sufficiently large multiplier
by Proposition~\ref{prop:expansion}, then a short path into
$\operatorname{int} K$, so the total multiplier exceeds $2$.
The resulting local holonomy diffeomorphism expands every tangent
vector by a factor greater than $2$ at $u$ by conformality. By
shrinking domains and using compactness we obtain finitely many
holonomy diffeomorphisms $f_i:U_i\to f_i(U_i)\subset\operatorname{int}K$
expanding every nonzero vector by a factor greater than $2$ throughout
$U_i$, with open $V_i$ covering $K$ and $\overline{V_i}$ compact in
$U_i$. The domains lie in the open transversals.

There is $r>0$ such that for every $u\in V_i$ the closed ball
$\overline B(f_i(u),2r)$ is a compact geodesically convex normal ball
inside $f_i(U_i)$. This follows by compactness of the finitely many
$f_i(\overline{V_i})$. On each such ball $f_i^{-1}$ is
$1/2$-Lipschitz by integration along minimizing geodesics.

Starting at $x$, reach $u_0\in K$ and inductively choose
$u_{j+1}=f_{i_j}(u_j)$ with $u_j\in V_{i_j}$. By compactness, some
$1\leq m<n$ give points $u_m,u_n$ in the same transversal at
distance less than $r/4$. Put
\[
 I=\overline B(u_n,r),\qquad
 h=f_{i_m}^{-1}\circ\cdots\circ f_{i_{n-1}}^{-1}.
\]
Each inverse takes the closed ball of radius $2r$ about $u_{j+1}$
into the ball of radius $r$ about $u_j$. Hence the composition
is defined and injective on a neighborhood of $I$. Starting with
radius $r$ instead gives
\[
 \operatorname{Lip}(h|_I)\leq 2^{-(n-m)},\qquad
 h(I)\subset\overline B(u_m,r/2)\subset\operatorname{int}I .
\]
The center $u_n$ lies on the leaf of $x$. Following the path to
$u_n$ by repeated applications of $h$ makes the total multiplier
tend to zero. This uses only finite iterates on that leaf, even
if the fixed point of $h$ lies on another leaf.
\end{proof}

\section{Weighted divergence in the transverse conformal class}
\label{sec:weight}

\begin{theorem}\label{th:weight}
Let \(\F\) be a smooth regular foliation on a closed manifold \(M\),
with positive dimension and codimension and a smooth holonomy-invariant
conformal class on \(Q\).
Suppose that every point can be joined in its leaf to the interior
of a closed transverse disk \(I\) admitting an injective holonomy map
\(h\) on a neighborhood of \(I\), with
\[
 h(I)\subset\operatorname{int} I,\qquad
 \operatorname{Lip}(h|_I)<1
\]
for some smooth metric on the disk. Both \(I\) and \(h\) may depend on
the point. Write \(C\) for the union of the compact leaves.

For every smooth leafwise metric \(b\) there is a smooth Riemannian
metric on \(M\) inducing \(b\) and a normal metric in the prescribed
class, together with a smooth positive function \(m\) on \(M\setminus C\).
The associated infinitesimal contraction field \(X\) satisfies
\[
 \operatorname{div}_{\nu_L}X
 \begin{cases}
 =0 & L\subset C,\\
 >0 & L\cap C=\varnothing ,
 \end{cases}
 \qquad
 \nu_L=
 \begin{cases}
  d\operatorname{vol}_{b,L} & L\subset C,\\
  m\,d\operatorname{vol}_{b,L} & L\cap C=\varnothing .
 \end{cases}
\]
If there are no compact leaves one may take \(m=1\).
\end{theorem}

The return hypothesis is the conclusion of Theorem~\ref{th:return}.
We may work on each of the finitely many connected components of
\(M\) separately, since the hypotheses restrict to each component
and the resulting metrics and weights combine on their disjoint union.
We use the Laplacian \(\Delta=\operatorname{div}_b\grad\) and the metric
\(b\) to pair leafwise covectors. Fix a representative \(G\) of the
normal conformal class. In a foliated chart with plaque coordinates
\(p\) and transverse coordinates \(s\) we can write
\[
 |v|_G=e^{-F(p,s)}|ds(v)|_{H(s)} .
\]
Indeed, one can take \(H\) from a local transversal by transport within
plaques. In this notation \(P=F-\tfrac{1}{2q}\log\det H(s)\),
so \(P\) differs from \(F\) only by a plaque constant.
Changes of chart add a plaque constant to \(F\), so that
\(\dd F\), \(\Delta F\) and \(X=\grad F\) are global. For a leafwise
path \(\gamma\) with holonomy \(h_\gamma\),
\[
 \int_\gamma \dd F=-\log\|Dh_\gamma\|_G .
\]
Adding a global function \(u\) to \(F\) amounts to replacing \(G\) by
\(e^{-2u}G\). We will make all changes of the potential in this way.

\subsection{Localizing the obstruction}

\begin{lemma}\label{lem:wt-returns}
There are finitely many compact leaves. Each carries a loop with strictly
contracting linear holonomy. There is an open neighborhood \(U\) of \(C\)
such that every leaf meeting \(U\) has closure meeting \(C\).
There is no nonzero locally finite invariant transverse measure supported
in \(M\setminus U\).
\end{lemma}

\begin{proof}
For a disk as in the theorem let \(c\) be the fixed point of \(h\).
A compact leaf is embedded, so it meets the closed transversal in a
finite set. If \(y\in I\) lies on that leaf then all \(h^n(y)\) belong
to this finite set and tend to \(c\). Injectivity gives \(y=c\).
A path reaching the interior of \(I\) can be followed through the same
chain of charts from all sufficiently close starting points, allowing
short moves inside plaques. Their leaves therefore meet \(I\).
Such a neighborhood meets at most one compact leaf. A finite subcover
proves finiteness.

For a starting point on a compact leaf the return fixes the point \(c\)
on this leaf and gives the required loop. Its derivative has spectral
radius less than one, hence has norm less than one in \(G\) by conformality.
The leaves through the entire starting neighborhood accumulate at \(c\)
by iteration. Let \(U\) be the union of these starting neighborhoods
over all points of \(C\), with \(U=\varnothing\) if \(C=\varnothing\).

A support point of a nonzero invariant transverse measure reaches
the interior of such an \(I\). By invariance the nested disks \(h^n(I)\)
all have the same finite positive mass. Their intersection is \(\{c\}\),
so \(c\) is an atom. The same mass occurs at every point of its leaf on
any local transversal. Cover \(M\) by the interiors of finitely many
compact product boxes contained in larger foliated charts. In each box
only finitely many plaques of this leaf can occur, by finiteness of the
mass on the compact transversal. The corresponding compact plaque pieces
cover the leaf in its own topology. Thus the atom lies on a compact leaf,
which rules out support in \(M\setminus U\).
\end{proof}

\paragraph{One-dimensional leaves.}
The suspension of \(x\mapsto 2x\) on \(\R P^1\) satisfies the return
hypothesis of Theorem~\ref{th:weight}, using the map near infinity
and its inverse near zero. Under this hypothesis with \(d=1\), every
nonempty closed saturated set contains a circle leaf. Indeed, a leaf
in the set reaches a contracting disk. Iteration puts the fixed point
in the set, and its loop has nontrivial holonomy, impossible on a line.

Now suppose the hypotheses of Theorem~\ref{th:main2} hold with \(d=1\).
By Theorem~\ref{th:return} and Lemma~\ref{lem:wt-returns}, only
finitely many leaves are circles. Choose a point outside them and
follow the unit tangent flow on the orientation cover of \(T\F\)
from a lift of that point. The forward limit set projects to a
nonempty closed saturated set containing a circle leaf. Thus the
limit set contains a periodic orbit above that circle.
The orientation cover restricts to two copies of the circle
since its tangent line is orientable. One circuit of the lifted
orbit thus projects to a generator of the leaf fundamental group.
The contracting loop of Lemma~\ref{lem:wt-returns} represents a
nonzero power of that generator. Hence the first return multiplier
differs from one. By conformality the orbit attracts or repels.
A repeller has arbitrarily small backward invariant neighborhoods.
If the trajectory enters any such neighborhood, its starting point
also belongs to it. Accumulation on a repeller would therefore
put the starting point on the orbit. Hence the trajectory enters a
trapping neighborhood where return multipliers are uniformly below one.
Since multipliers between returns are bounded, \(J\) along the projected
trajectory tends to zero. The same holds in reverse time.
On the original line leaf, holonomy depends only on the endpoints,
so \(J\) is bounded over all paths from the chosen point,
contradicting Proposition~\ref{prop:expansion}.
Thus the weak hyperbolicity and conformality hypotheses of
Theorem~\ref{th:main2} together force \(d\ge2\).

We will apply the following sign criterion only after eliminating the
drift in a weighted equation. The support restriction is essential
when \(C\ne\varnothing\).

\begin{lemma}\label{lem:wt-sign}
If \(\mu\) is a harmonic probability for \(\Delta\) supported in
\(M\setminus U\), then \(\int_M\Delta F\,d\mu>0\). The same holds after
adding any global smooth function to \(F\).
\end{lemma}

\begin{proof}
We specify the local input from Deroin and Kleptsyn, using the
numbering of the preprint \cite{DK}. Their Theorem~1.1 concerns a
global dichotomy and cannot by itself give the required sign in
the presence of compact leaves. Instead we use two statements about
an individual minimal set \(Y\) of a transversely conformal foliation
on a compact manifold.
\begin{enumerate}
\item By \cite[Theorem~B, p.~7]{DK}, if \(Y\) carries no nonzero
invariant transverse measure, there is a unique harmonic probability
\(\eta_Y\) on \(Y\), with negative transverse Lyapunov exponent.
\item Given such an ergodic probability of negative exponent on
\(Y\ne M\), the attraction assertion of \cite[Theorem~A, p.~6]{DK}
gives an open neighborhood of \(Y\) from each point of which Brownian
paths are equidistributed for \(\eta_Y\) with positive probability.
\end{enumerate}
Neither assertion requires the absence of invariant transverse
measures on other minimal sets. The transverse maps in our charts
are conformal for the metrics induced on transversals by \(G\).
The smoothness assumptions here imply the \(C^1\) regularity used
there, including in real codimension one. Neither statement assumes
transverse orientability. For the reduction in codimension one via
the transverse orientation double cover see \cite[\S2, p.~10]{DK}.
Indeed, a minimal set in the preimage of \(Y\) projects onto \(Y\)
and any invariant transverse measure on it pushes forward. Brownian
paths project to Brownian paths with the same transverse exponent.
Thus the almost sure equidistribution in Theorem~A descends to
every starting point in \(Y\), giving uniqueness by stationarity,
and the attracting neighborhood projects to a neighborhood of \(Y\).

We take Brownian motion with generator \(\Delta\), as in
\cite[\S1.1, p.~2]{DK}. We use the characterization of harmonic
probabilities by \(\int\Delta v\,d\mu=0\) for all \(v\in C^\infty(M)\)
and the equivalence with stationarity for the heat semigroup
\cite{Ga,Can}. Smooth tests suffice here since in smooth product
charts a partition of unity and mollification approximate tests
with continuous plaque derivatives through order two together with
those derivatives. In particular the integral in the statement is
unchanged by the indicated addition.

Given the probability in the hypothesis, the probabilities satisfying
these equations and the support restriction form a nonempty weakly
compact face of the harmonic probabilities. Indeed, the condition
\(\mu(U)=0\) is weakly closed since \(\mu\mapsto\mu(U)\) is lower
semicontinuous for open \(U\), and it passes to both components of
any nontrivial convex decomposition by positivity.
The continuous function \(\Delta F\) gives a continuous affine
functional on this face by integration. Its minimum is attained and
the minimizing face has an extreme point \(\eta\) by the
Krein--Milman theorem. An extreme point of a face is extreme in
the containing convex set, so \(\eta\) is extreme among all harmonic
probabilities and hence ergodic in the sense of \cite[\S1.2, p.~5]{DK}.
Its support is saturated. Indeed, if an open set meets the leaf of
a support point, the probability of being in that open set at
a fixed positive time is positive at the point by positivity of the
leafwise heat kernel. This remains true in a neighborhood by lower
semicontinuity, obtained by approximating the open-set indicator
from below by continuous functions and using the Feller property
of the smooth diffusion. Stationarity gives positive measure to the
open set. In particular, when \(d=1\) no such probability exists,
since every nonempty closed saturated set then meets \(C\).
Choose a minimal closed
saturated set \(Y\) in the support. An invariant transverse measure on \(Y\) is
finite on compact transversals and extends by zero to an invariant
transverse measure supported in \(Y\subset M\setminus U\).
Lemma~\ref{lem:wt-returns} excludes such a nonzero measure.
Apply the first assertion above to this \(Y\).
The resulting probability \(\eta_Y\) is ergodic by uniqueness,
since any decomposition must still be supported on \(Y\).

If \(Y=M\), uniqueness gives \(\eta=\eta_Y\). Otherwise the
neighborhood in the second assertion above has positive
\(\eta\)-mass since \(Y\subset\operatorname{supp}\eta\). At
\(\eta\)-almost every starting point almost every Brownian path is
equidistributed for \(\eta\), by the random ergodic theorem
and the pointwise ergodic theorem applied to a countable dense
family of continuous functions \cite[\S1.2, pp.~5--6]{DK}.
Uniqueness of the limit of empirical measures gives \(\eta=\eta_Y\)
also in this case. This argument requires no positive mass assumption
on \(Y\) itself.

The log length of a locally holonomy-parallel normal vector is
\(-F\) up to a plaque constant. Thus the exponent formula in
\cite[Lemma~3.1, p.~20]{DK} gives
\[
 0>\lambda(\eta)=-\int_M\Delta F\,d\eta .
\]
This proves positivity at the minimum.
\end{proof}

\subsection{A weight and two normal corrections}

First arrange \(\Delta_L F_0=0\) on each compact leaf \(L\).
Indeed \(\Delta_L F\) integrates to zero as the divergence of a global
vector field on \(L\). Solve \(\Delta_L u=-\Delta_L F\) there and
extend the solutions smoothly using disjoint tubular neighborhoods.
Set \(F_0=F+u\) and \(G_0=e^{-2u}G\). On each such leaf the one-form
\(\alpha=(\dd F_0)|_L\) satisfies
\[
 \operatorname{div}_L\alpha^\sharp=0,\qquad \alpha\not\equiv0 ,
\]
since its period on the contracting loop is positive.

Take disjoint tubes with closures in \(U\), modeled on neighborhoods of
the zero sections of \(Q|_L\). Choose the identifications so that the
fiber derivative along the zero section induces the identity on the
normal quotient. Write \((x,v)\) for a point in a tube, with \(x\in L\),
and put \(r=|v|_{G_0(x)}\). These choices remain fixed below. Fix a real
number \(\beta>2\). Choose a smooth positive \(m\) on \(M\setminus C\)
equal to \(r^{-\beta}\) near each deleted leaf and equal to one outside
the tubes. Define
\[
 \begin{aligned}
 D f&=\Delta f+\langle\dd\log m,\dd f\rangle
       &&\text{on }M\setminus C,\\
 D_0 f&=\Delta f+\beta\langle\dd F_0,\dd f\rangle
       &&\text{on }M .
 \end{aligned}
\]
These expressions also act on plaque potentials, with globally defined
outputs. The desired weighted divergence off \(C\) is \(D\) applied to
the final potential. If \(C=\varnothing\), set \(F_0=F\), \(m=1\) and
skip the local construction.

\begin{lemma}\label{lem:wt-tube}
There is a potential \(F_*\) differing from \(F_0\) by a global smooth
function vanishing on \(C\), with \(\Delta_L F_*=0\) on every compact
leaf. In a sufficiently small punctured tube about each such \(L\),
\begin{equation}\label{eq:wt-tube}
 DF_*(x,v)\ \ge\ \tfrac{\beta}{2}|\alpha(x)|^2+r^2 .
\end{equation}
There is also a smooth function \(z=a(x)r^2\), with \(a>0\) on \(L\),
satisfying
\begin{equation}\label{eq:wt-test}
 Dz=-r^2+O(r^3),\qquad |\dd z|=O(r^2).
\end{equation}
\end{lemma}

\begin{proof}
In a chart where \(L\) is given locally by \(s=0\), use the expression
for \(G_0\) with potential \(F_0\). The fiber derivative condition gives
\[
 r^2(p,s)=e^{-2F_0(p,0)}|s|^2_{H(0)}+O(|s|^3).
\]
Here and in the normal Taylor expansions below the remainder estimates
hold also after up to two plaque derivatives, by smoothness and Taylor's
formula with parameters. We may work on finitely many smaller charts
around \(L\), so the estimates are uniform. Dividing by the leading
term and taking logarithms gives
\[
 \dd\log r=-\dd F_0+O(r),\qquad
 |\Delta\log r|=O(1),\qquad
 |(D-D_0)f|\le A r|\dd f|
\]
for some \(A\). In particular \( |\dd r|=O(r)\) and \(Dr=O(r)\).
No smooth extension of the drift of \(D\) across \(L\) is needed.

Normalize linear holonomy on \(Q|_L\) by its length factor in \(G_0\).
The result is a flat metric connection \(\nabla\). Indeed, in charts
with \(H(0)\) Euclidean the frames
\(e^{F_0(p,0)}[\partial_{s_k}]\) are orthonormal, with locally
constant orthogonal transitions given by the normalized transverse
derivatives at \(s=0\). Use the induced connection on
\(E_j=\operatorname{Sym}^j((Q|_L)^*)\), and let
\(\Delta^\nabla\) denote the componentwise Laplacian in parallel
orthonormal frames. For \(B\in C^\infty(L,E_j)\) write
\(\phi_B(x,v)=B_x(v,\ldots,v)\). We claim
\begin{equation}\label{eq:wt-normal}
 \begin{aligned}
 D_0\phi_B&=\phi_{P_j B}+O(r^{j+1}),\\
 P_j B&=\Delta^\nabla B+(\beta-2j)\nabla_{\alpha^\sharp}B
              -j(\beta-j)|\alpha|^2B .
 \end{aligned}
\end{equation}
In the chart above the leading term of \(\phi_B\) is
\(e^{-jF_0(p,0)}B(p)[s,\ldots,s]\) in the indicated frame.
The base point changes by \(O(|s|)\) and the error in the linear
approximation to the fiber coordinate is \(O(|s|^2)\).
The coefficients of \(D_0\) can be evaluated at \(s=0\) up to an
error of order \(r^{j+1}\) in the output, since only plaque derivatives
occur. In a parallel frame, for a scalar component \(b_0\) and
the local potential \(f_0=F_0|_L\), the product rule gives
\[
 e^{jf_0}(\Delta_L+\beta\langle\alpha,d_L\,\cdot\,\rangle)
 (e^{-jf_0}b_0)
 =\Delta_L b_0+(\beta-2j)\langle\alpha,d_L b_0\rangle
 -j(\beta-j)|\alpha|^2b_0 .
\]
Here \(\Delta_L f_0=0\). This proves \eqref{eq:wt-normal}.

For \(j=1,2\), integration with respect to the metric density on \(L\)
gives
\[
 -\int_L\langle B,P_j B\rangle
 =\int_L|\nabla B|^2+j(\beta-j)\int_L|\alpha|^2|B|^2 .
\]
The drift term integrates to zero because \(\alpha^\sharp\) is
divergence free. We chose \(\beta>2\) precisely so that
\(j(\beta-j)>0\) for both \(j=1\) and \(j=2\). The right side controls the squared \(H^1\)-norm.
Otherwise a sequence of unit \(H^1\)-norm with energy tending to zero
would converge along a subsequence in \(L^2\) to a parallel section.
Its norm would be constant and the second integral would force it to
vanish. This contradicts normalization since the derivatives also tend
to zero. The bounded bilinear form of \(-P_j\) is thus coercive, so
Lax--Milgram and elliptic regularity give a unique smooth solution for
each smooth right side.

Write
\[
 D_0F_0(x,v)=\beta|\alpha(x)|^2+\phi_{B_1}(x,v)+O(r^2).
\]
Solve \(P_1 A_1=-B_1\) and set \(F'=F_0+\phi_{A_1}\) in the tube.
Then \(D_0F'=\beta|\alpha(x)|^2+O(r^2)\) and
\(|\dd F'|\le A'(|\alpha(x)|+r)\) for some \(A'\). The comparison of
the two operators and Young's inequality yield
\[
 DF'\ge \tfrac{\beta}{2}|\alpha(x)|^2-C_0 r^2
\]
for some \(C_0\ge0\). Since \(G_0|_L\) is parallel, the radial part of
\(P_2\) acts on its scalar coefficient. Solve
\[
 \Delta_L a+(\beta-4)\langle\alpha,d_La\rangle
             -2(\beta-2)|\alpha|^2a=-1 .
\]
The same coercivity argument applies to scalars. At a nonpositive
minimum the left side would be nonnegative, so \(a>0\).
For \(z=a(x)r^2\), formula \eqref{eq:wt-normal} gives
\(D_0z=-r^2+O(r^3)\). Since \(|\dd z|=O(r^2)\), the comparison gives
\eqref{eq:wt-test}. Shrink the tube so that \(Dz\le-r^2/2\) and take
\(F_*=F'-2(C_0+1)z\) there. Cutting off both corrections inside the
original tube preserves \eqref{eq:wt-tube} in a smaller tube. Both
corrections vanish on \(L\), preserving its harmonic potential.
\end{proof}

\subsection{Separation on the complement of the compact leaves}

The separation argument in the proof of \cite[Lemma~3.4, p.~23]{DK}
uses harmonic probabilities to test a sign condition modulo
leafwise Laplacians. Here the operator has a drift and the test
functions vanish near the compact leaves. Dividing by a positive
function on the complement restores a separation problem on a
compact space. We must then control the mass of the resulting
measure near the missing leaves.

\begin{proof}[Proof of Theorem~\ref{th:weight}]
Use Lemma~\ref{lem:wt-tube}, taking \(F_*=F\) if \(C=\varnothing\).
Choose a smooth positive function \(w\) on \(M\setminus C\) equal to
\(DF_*\) in small punctured tubes, which is possible by
\eqref{eq:wt-tube}. For \(C=\varnothing\) take \(w=1\). On the compact
space \(M\) consider the continuous function \(f\) and vector subspace
\(V\subset C(M)\) given by
\[
 f|_{M\setminus C}=\frac{DF_*}{w},\qquad f|_C=1,\qquad
 V=\left\{\frac{Du}{w}\ \middle|\ u\in C^\infty_c(M\setminus C)\right\},
\]
where the functions in \(V\) are extended by zero on \(C\).
In particular \(f=1\) on a neighborhood of \(C\).

Suppose \(f+V\) misses the open cone of strictly positive functions.
Hahn--Banach separation and the Riesz representation theorem give a
nonzero finite positive measure \(\sigma\) annihilating \(V\) with
\(\int f\,d\sigma\le0\). Indeed, scaling the positive cone forces the
separating functional to be nonnegative there with infimum zero, and
translation along \(V\) forces it to vanish on \(V\). The measure
\(\lambda=w^{-1}\sigma|_{M\setminus C}\) is nonzero. Otherwise
\(\int f\,d\sigma=\sigma(M)>0\) since \(f|_C=1\).
It is locally finite on \(M\setminus C\) and satisfies
\begin{equation}\label{eq:wt-sep}
 \begin{gathered}
 \int Du\,d\lambda=0\qquad\bigl(u\in C^\infty_c(M\setminus C)\bigr),\\
 \int w\,d\lambda<\infty,\qquad
 \sigma(C)+\int DF_*\,d\lambda\le0 .
 \end{gathered}
\end{equation}
The last integral converges absolutely because \(f\) is bounded.
Although the total mass of \(\lambda\) might at first be infinite,
\eqref{eq:wt-tube} gives \(\int r^2\,d\lambda<\infty\) in each small
punctured tube.

If \(C=\varnothing\), then \(\lambda=\sigma\) is already finite.
For \(C\ne\varnothing\) we show that \(\lambda\) vanishes near every
deleted leaf. Around each such leaf choose a tube with \(Dz\le-r^2/2\).
Let \(b_0>0\) be the minimum of the boundary values of \(z\) over
these finitely many tubes. Choose a smooth nondecreasing concave
function \(\xi\) on \([0,\infty)\) with \(\xi(0)=0\), positive derivative
near zero and \(\xi=1\) on \([b_0/2,\infty)\). Such a function is obtained
by integrating a nonnegative nonincreasing cutoff and normalizing.
Set \(H=\xi(z)\) in each of these tubes and \(H=1\) elsewhere.
Then
\[
 DH=\xi'(z)Dz+\xi''(z)|\dd z|^2\le0
\]
in the tubes, with strict inequality near the deleted leaves. There
\(H,|\dd H|,DH\) are \(O(r^2)\). Let \(\zeta_\varepsilon\) vanish for
\(r\le\varepsilon\) and equal one for \(r\ge2\varepsilon\) and outside
the tubes, using a fixed smooth cutoff in \(r/\varepsilon\).
The bounds \(|\dd r|,Dr=O(r)\) give uniform bounds for
\(|\dd\zeta_\varepsilon|\) and \(D\zeta_\varepsilon\).
Testing \eqref{eq:wt-sep} with \(\zeta_\varepsilon H\) and using the
product rule gives, with a constant \(A''\) independent of \(\varepsilon\),
\[
 \int |D(\zeta_\varepsilon H)-DH|\,d\lambda
 \le A''\sum_{L\subset C}
        \int_{0<r_L\le2\varepsilon} r_L^2\,d\lambda
 \longrightarrow0 ,
\]
where \(r_L\) is the radius in the corresponding tube. Hence
\(\int DH\,d\lambda=0\). The strict sign excludes mass in smaller
punctured tubes. The extension of \(\lambda\) by zero across \(C\) is
therefore finite, with support disjoint from \(C\).

This support is saturated. In a relatively compact product chart in
\(M\setminus C\), disintegrate over the transverse coordinate \(s\).
Test the first equation of \eqref{eq:wt-sep} against products of a plaque
test and a transverse test. By taking a countable dense family of plaque
tests we find that almost every conditional measure annihilates \(D_s\),
the restriction of \(D\) to its plaque. Since
\(D_s=m^{-1}\operatorname{div}_b(m\grad)\) there, the distribution
representing that measure relative to \(m\,d\operatorname{vol}_{b,L}\)
is \(D_s\)-harmonic. Elliptic regularity and the strong maximum principle
make it smooth and strictly positive on the connected plaque. For any
\(s\) in the support of the transverse marginal, every product
neighborhood of any point of its plaque meets a positive marginal mass
of these full-support conditional measures. It therefore has positive
mass. This proves saturation, including at exceptional parameters.

A closed saturated set disjoint from \(C\) misses \(U\) by
Lemma~\ref{lem:wt-returns}. The support of \(\lambda\) consequently
has a neighborhood on which \(m=1\) and \(D=\Delta\), since the
closed tubes lie in \(U\). Multiplying each global smooth test by
a cutoff supported in \(M\setminus C\) and equal to one near this
support shows that the normalized measure is harmonic for \(\Delta\).
When \(C=\varnothing\), this follows directly from \eqref{eq:wt-sep}.
Lemma~\ref{lem:wt-sign} now gives
\[
 \int DF_*\,d\lambda=\int\Delta F_*\,d\lambda>0 ,
\]
contradicting \eqref{eq:wt-sep}.

Thus there exists \(u\in C^\infty_c(M\setminus C)\) with
\(D(F_*+u)>0\) on the complement. Extend \(u\) by zero on \(C\) and set
\(F_1=F_*+u\). The smooth metric \(G_1=e^{-2(F_1-F)}G\) is well defined
because \(F_1-F\) is global. Pull it back to a smooth complement of
\(T\F\) by the quotient map and take the orthogonal sum with \(b\).
For \(X=\grad F_1\) the divergences in the theorem are respectively
\(\Delta_L F_1=0\) on the compact leaves and
\(m^{-1}\operatorname{div}_b(mX)=DF_1>0\) on the others.
\end{proof}

\section{An affine circle suspension}\label{sec:affine}

The circle action in Hurder \cite[Example~8.1]{Hcircle} and the
surface suspension in Carrasco, Rego and Rodriguez-Hertz
\cite[Example~4.5]{CRH} provide a useful case with a compact leaf.
We compute a sharp expansion bound for a particular list of words
and give a direct metric construction. The reciprocal of the
function $U$ below is the upper half-plane Poisson kernel, up to
normalization. For a related normal density in a different
suspension see Adachi \cite[\S5]{Adachi}.

\subsection{Four words}

On $\R P^1$ let $A(x)=2x$ and $B(x)=x+1$. Map the standard generators
$a_1,a_2$ of the fundamental group of a closed orientable surface $S$
of genus two to $A,B$ respectively, and $b_1,b_2$ to the identity.
This defines a representation $\theta$ since both commutators are trivial.
The quotient of $\widetilde S\times\R P^1$ by
$\gamma(p,x)=(\gamma p,\theta(\gamma)x)$ carries the foliation by
horizontal plaques. The leaf at infinity is compact. The translation $B$
makes every orbit in the affine chart infinite, so this is the only
compact leaf.

In the metric $|dx|/(1+x^2)$ the derivative norms are
\[
 \|DA^{-1}(x)\|=\frac{2(1+x^2)}{4+x^2},\qquad
 \|D(A\circ B^{-n})(x)\|=\frac{2(1+x^2)}{1+4(x-n)^2}
 \quad(n=-1,0,1).
\]
At infinity the norms are $2$ and $1/2$, respectively.
The maximum of the four norms has minimum $5/4$. Indeed, for
$|x|\le1/2$ use $n=0$, and for $|x|\ge2$ use $A^{-1}$. On
$1/2\le |x|\le3/2$ take $n=\operatorname{sgn}x$, giving at least
$(5/2)/2$. On $3/2\le|x|\le2$ the same choice gives at least
$(13/2)/5$. At $x=1/2$ the maximum is $5/4$.
Every word occurs as a holonomy map on a fixed fiber after choosing
the direction of the base loop. Choose a smooth normal metric
restricting to the indicated metric on that fiber. Such an extension
exists by a tubular neighborhood and a partition of unity.
Iteration of the expanding choices gives arbitrarily large length
multipliers from each point of that fiber. Any other point can first
reach the fiber along its leaf, with a fixed positive multiplier.
Proposition~\ref{prop:expansion} proves weak hyperbolicity.

\subsection{An explicit density for affine holonomy}

The following construction works over any closed connected
Riemannian manifold $S$ of positive dimension. Let $\pi_1(S)$ act
by $x\mapsto c_\gamma x+b_\gamma$ with $c_\gamma>0$.
Use the lifted metric on the horizontal leaves.
We give a choice of normal metric excluding compact leafwise
attractors without an expansion assumption.

Let $\alpha$ be the harmonic one-form with periods $\log c_\gamma$
and $H$ a primitive on the universal cover, so that
$H(\gamma p)=H(p)+\log c_\gamma$. Obtain an equivariant function
$Z_0$ with $Z_0(\gamma p)=c_\gamma Z_0(p)+b_\gamma$ by taking an
affine partition-of-unity average of local sections. For
$Z=Z_0+e^H v$, where $v$ descends to $S$, minimize
\[
 \int_S|\beta_0+Tv|^2\,d\operatorname{vol}_S,\qquad
 \beta_0=e^{-H}dZ_0,\qquad Tv=dv+v\alpha .
\]
Both one-forms in the integrand descend. Since $\alpha$ is
coclosed, $T^*T=-\Delta+|\alpha|^2$. If $\alpha\not\equiv0$ this
elliptic operator has trivial kernel by its energy identity.
If $\alpha=0$, solve on functions of mean zero since $T^*\beta_0$
is orthogonal to constants. Thus $T^*Tv=-T^*\beta_0$ has a smooth
solution, and with $\beta=e^{-H}dZ$ the equation $T^*\beta=0$ gives
\[
 \Delta Z=2\langle dH,dZ\rangle .
\]
Give the normal line the length element $|dx|/U$, where
\[
 U=e^H+e^{-H}(x-Z)^2 .
\]
Under a deck transformation $U$ is multiplied by $c_\gamma$, so
the metric descends. For $t=1/x$ its length element is
$|dt|/(t^2e^H+e^{-H}(1-tZ)^2)$, smooth and positive through infinity.

On the affine part put $r=e^{-H}(x-Z)$. This function is invariant.
At fixed $x$, the equation for $Z$ and $\Delta H=0$ give
\[
 \Delta U=U|dH|^2+2e^{-H}|dZ|^2 .
\]
The mixed terms cancel since their sum is
$2e^{-H}(x-Z)(2\langle dH,dZ\rangle-\Delta Z)$.
Here $X=\grad\log U$ and $U=e^H(1+r^2)$. Using
$\dd r=-r\alpha-\beta$ we get, for
$\nu=(1+r^2)d\operatorname{vol}_b$,
\begin{align*}
 \operatorname{div}_{\nu}X
 &=\frac{\Delta U}{U}-\langle\alpha,\dd\log U\rangle\\
 &=\frac{2}{1+r^2}
   \bigl(|\beta|^2+r\langle\alpha,\beta\rangle+r^2|\alpha|^2\bigr)
 \ \ge\ 0 .
\end{align*}
This inequality also covers any compact leaves corresponding
to finite orbits in the affine chart. At infinity the field is
$-\grad H$, with zero ordinary divergence.
Lemma~\ref{lem:volume} applies on every leaf. The weight on the
affine part is allowed to diverge at the section at infinity.

\section{Unavoidable compact attractors in higher codimension}
\label{sec:counter}

Transverse expansion in some direction gives little control over the
transverse volume. We construct a suspension in which two compact
leaves have return Jacobians on opposite sides of one. On leaves
connecting them, the potential for volume contraction tends to
$-\infty$ at both ends. This behavior persists under every change of
the ambient metric.

\begin{theorem}\label{th:counter}
For every $d\geq 1$ and $q\geq 2$ there is a smooth foliation $\F$ of
dimension $d$ and codimension $q$ on a closed connected manifold $M$
with the following properties.
\begin{enumerate}
\item The foliation satisfies \eqref{eq:weak} for every smooth Riemannian
metric on $M$. Its linear holonomy preserves no transverse conformal
structure.
\item There is a countable family of noncompact leaves with dense union
such that, for every smooth metric and every leaf $L$ in the family,
the normalized transverse volume contraction field $X$ has a nonempty
compact connected invariant set $K\subsetneq L$ attracting a neighborhood
in $L$. There is a compact neighborhood $D$ of $K$ in $L$ with
$\Phi_\tau(D)\subset\operatorname{int}_L D$ for all $\tau>0$, where
$\Phi$ is the flow of $X$. The sets $D$ and $K$ may depend on the metric.
\item For each such $L$, the smooth metrics for which $X|_L$ has a
hyperbolic sink form an open dense set in the $C^\infty$ topology.
A residual set of metrics has this property on all the indicated leaves
simultaneously.
\item Some smooth metric gives $X$ no attracting equilibrium on any leaf.
\end{enumerate}
\end{theorem}

\subsection{The return map}

Put $\sigma=(-1)^{q+1}$ and define an integer matrix $A$ by
\[
 (Az)_1=\sigma z_q,\qquad
 (Az)_i=z_{i-1}\quad(2\leq i<q),\qquad
 (Az)_q=z_{q-1}+4z_q .
\]
Its determinant is one and its characteristic polynomial is
$p(t)=t^q-4t^{q-1}-\sigma$. On the unit circle
$|t^q-\sigma|\leq 2<4$. By Rouch\'e's theorem $q-1$ roots, counted with
multiplicity, lie in the open unit disk. Since $p(3)<0<p(5)$, the
remaining root is simple and real, with $3<\lambda<5$.
Let $w$ be its eigenvector normalized by $w_q=1$, which is possible
by the first $q-1$ rows. Write
$\R^q=\R w\oplus E^s$ using the real stable subspace.
For $\beta$ strictly between the spectral radius of $A|_{E^s}$ and one,
the norm
\[
 \|v\|_s=\sum_{j\geq 0}\beta^{-j}|A^jv|,\qquad v\in E^s,
\]
is finite by the Jordan normal form, with $|\cdot|$ the Euclidean norm.
It satisfies $\|Av\|_s\leq\beta\|v\|_s$ and $|v_q|\leq\|v\|_s$.

On $\R^q$ set
\[
 \varphi(z)=\frac{\sin(2\pi z_q)}{20\pi},
 \qquad \widetilde F(z)=Az+\varphi(z)w.
\]
In the coordinates $z=uw+v$ this map sends $(u,v)$ to
$(\lambda u+\varphi(uw+v),Av)$. The second coordinate determines $v$,
and for fixed $v$ the first is onto with derivative at least
$\lambda-1/10$. Thus $\widetilde F$ is a diffeomorphism. The identity
$\widetilde F(z+k)=\widetilde F(z)+Ak$ for $k\in\mathbb Z^q$ and
unimodularity give a diffeomorphism $F$ of $\mathbb T^q$.
The triangular derivative gives
\[
 J(z)=\det DF(z)=1+\frac{\cos(2\pi z_q)}{10\lambda}.
\]
Both $A$ and $F$ fix $p_-=(1/2,\ldots,1/2)$ and $p_+=0$ on the torus.
In particular $J(p_-)<1<J(p_+)$.

Choose a closed connected $(d-1)$-manifold $N$, a point if $d=1$.
Take the quotient
\[
 M=(\mathbb T^q\times\R\times N)/{\sim},
 \qquad (z,t+1,p)\sim(Fz,t,p),
\]
and descend the foliation by the slices $z=\mathrm{constant}$.
The vector field $\partial_t$ descends as well. At each fixed point
the return derivative has an eigenvalue greater than one and $q-1$
eigenvalues of modulus less than one. A similarity of an inner product
space has all eigenvalues of the same modulus, so no invariant transverse
conformal structure exists.

In fact there is no holonomy map taking a closed transverse disk into its
interior as a strict contraction. Such a map would have a fixed point.
In transverse coordinates the holonomy germ of a loop there is conjugate
to the germ of $F^m$ at a fixed point of $F^m$, where $m$ is the winding
number in the suspension coordinate. For $m=0$ the germ is the identity.
For $m>0$ the derivative expands the line $\R w$, and for $m<0$ its
induced map on the quotient by that line is $A^m|_{E^s}$, with all
eigenvalues of modulus greater than one. None can be a contraction at
the fixed point.

\subsection{Separation of local projections}

We verify \eqref{eq:weak} directly. Equip $\R^q$ with the norm
$\|uw+v\|_*=\max\{|u|,\|v\|_s\}$. If the difference of two lifts is
$uw+v$ and that of their images under $\widetilde F$ is $u'w+v'$, then
\[
 v'=Av,\qquad |u'-\lambda u|\leq (|u|+\|v\|_s)/10.
\]
The cone $|u|\geq\|v\|_s$ is forward invariant and in it
$|u'|\geq(\lambda-1/5)|u|$. Outside the cone the stable component after
$k$ backward steps has norm at least $\beta^{-k}\|v\|_s$. Hence for
each pair there is a single sign $\theta\in\{-1,1\}$ such that for
every $k\geq 0$
\[
 \delta_k=
 \|\widetilde F^{\theta k}(\widetilde z')-
   \widetilde F^{\theta k}(\widetilde z)\|_*
 \geq \mu^k\delta_0,\qquad
 \mu=\min\{\lambda-1/5,\beta^{-1}\}>1 .
\]
This estimate concerns actual differences of lifts.

Fix any smooth metric $g$. Represent close points $x,y$ by close lifts
$(z,t,p),(z',t',p')$ in the suspension cover, with $0\leq t\leq 1$ and
$-1\leq t'\leq 2$. Choose close lifts of $z,z'$ to $\R^q$.
There are uniform constants $0<c\leq C$ and $r>0$ such that
\[
 c\delta_0\leq d_0^g(x,y)\leq C\delta_0,\qquad
 \delta_0\leq C d_g(x,y).
\]
Moreover, throughout the strip $-2\leq t\leq 3$, two representatives
with identical leaf coordinates and transverse difference of norm
$\delta<r$ have both directed local projection distances between
$c\delta$ and $C\delta$.

Indeed, cover this compact strip by finitely many smaller product boxes
inside larger ones projecting injectively to $M$, with local lifts of
$z$ as plaque labels. In each larger box the local nearest point on a
nearby plaque varies smoothly with the source and the target label by
the inverse function theorem for the plaque normal exponential map
with parameters. For the upper bound use the point on the target
plaque with the source leaf coordinates. For the lower bound integrate
the bounded differential of the label along the short minimizing
geodesic to the projection. The same differential bound along the
geodesic from $x$ to $y$ gives the last inequality. Compactness gives
uniform margins for these comparisons, including on overlaps of the
smaller boxes. Decrease $r$ to ensure $Cr<r_0$ and take $r$ less than half the norm of the shortest
nonzero lattice vector.

Let $B\geq 1$ bound the Lipschitz constants of $\widetilde F^{\pm1}$,
which are finite by periodicity of their derivatives. Choose
$0<\eta<r/B$. For $0<\delta_0<\eta$, let $n$ be the first index with
$\delta_n\geq\eta$. Then
\[
 \eta\leq\delta_n<B\eta<r,\qquad
 n\leq 1+\frac{\log(\eta/\delta_0)}{\log\mu}.
\]
Follow $(z,t+\theta\tau,p)$ for $0\leq\tau\leq n$. Use
$(z',t+\theta\tau,p)$ to specify the target plaque, initially the
plaque of $y$. This auxiliary point need not be the nearest point.
At time $\tau=k+s$, $0\leq s\leq 1$, the two representatives are
\[
 (F^{\theta k}z,t+\theta s,p),\qquad
 (F^{\theta k}z',t+\theta s,p).
\]
Their transverse difference has norm $\delta_k<r$. At integer times the
deck transformation changes both labels by the same map $F^\theta$.
Thus the indicated target plaques continue the initial branch, and
the local nearest points agree on overlaps by local uniqueness.
At time $n$ the projection distance is at least $c\eta$. Interchanging
the two points and using $t',p'$ in place of $t,p$ gives the same
estimate for the other direction. Either estimate alone suffices
because $d_R^g$ is the maximum of the two directed quantities.

Set $L_g=\sup_M|\partial_t|_g$ and $\varepsilon=c\eta/2$. Each source
path has length at most
\[
 L_g n\leq
 \frac{L_g}{\log\mu}\log\frac{\varepsilon}{d_0^g(x,y)}
 +L_g\left(1+\frac{\log(C\eta/\varepsilon)}{\log\mu}\right).
\]
By taking the initial ambient distance sufficiently small we ensure
$\delta_0<\eta$ and $d_0^g(x,y)<\varepsilon/e$. For $d_0^g(x,y)>0$ the
constant term can therefore be absorbed into the coefficient of the
logarithm. This proves \eqref{eq:weak}.

\subsection{A dense family of connecting leaves}

The uniformly convergent series
\[
 h(z)=\sum_{j\geq 0}\lambda^{-j-1}\varphi(\widetilde F^j z),
 \qquad \widetilde H(z)=z+h(z)w
\]
defines a bounded continuous periodic function $h$ with
$\lambda h=\varphi+h\circ\widetilde F$. Thus
$\widetilde H\circ\widetilde F=A\circ\widetilde H$.
Two points with the same image lie on one line parallel to $w$, and
their forward iterates remain at bounded distance since $h$ is bounded.
Expansion on this line forces the points to coincide. On each such line
$\widetilde H$ is onto by continuity and bounded displacement.
Bounded displacement makes this continuous bijection proper,
so its inverse is continuous. Lattice equivariance now gives a
homeomorphism $H$ of the torus
conjugating $F$ to $A$. It fixes $p_\pm$ since every summand vanishes
on their orbits.

Fix lifts $\widetilde p_\pm$. For each $k\in\mathbb Z^q$ the line
$\widetilde p_-+\R w$ meets $\widetilde p_++k+E^s$ in one point.
Its projection $y$ tends under $A$ to $p_-$ in backward time and to
$p_+$ in forward time. These intersections are dense on the line.
Indeed, if $\ell(uw+v)=u$, their parameters form a translate of
$\ell(\mathbb Z^q)$. For any $k$ with $\ell(k)\ne 0$ this subgroup
contains $\ell(A^{-n}k)=\lambda^{-n}\ell(k)$ for every $n\geq 0$,
so it is dense in $\R$.

The line projects densely to the torus. Otherwise there would have to
be a nonzero integer row $m$ with $mw=0$. To see this, if all $mw$
are nonzero for $m\ne0$, each nonconstant Fourier character averages
to zero in the limit along long segments of the line. Uniform
approximation by trigonometric polynomials gives the Haar average for
every continuous function, which implies density by testing functions
supported in open balls. But $mw=0$ implies $mA^n\to 0$ by contraction
on $E^s$, impossible for nonzero integer rows.

We thus obtain a countable dense set of points $z_*=H^{-1}y$ with
\[
 F^n z_*\longrightarrow p_\pm\qquad(n\to\pm\infty).
\]
Each orbit is aperiodic since the limits differ. The corresponding
leaves have dense union, and each is parametrized in its intrinsic
topology by $(t,p)\mapsto[z_*,t,p]$ from $\R\times N$. Indeed the
slice has trivial stabilizer under the deck group.

\subsection{The potential and its trapping regions}

For any smooth metric on $M$, write the lifted volume density of the
metric $G$ on $Q$ as $\rho(z,t,p)|dz|$ in the torus coordinates.
The gluing rule is
\[
 \rho(z,t+1,p)=J(z)\rho(Fz,t,p).
\]
On each of the above leaves $L$, the normalized field is $X=\grad P$
for the single-valued function $P(t,p)=-q^{-1}\log\rho(z_*,t,p)$,
with gradient taken in the induced leaf metric $b$. Put $j=\log J$.
For $n\geq 1$ and $0\leq s\leq 1$ the gluing rule gives
\begin{align*}
 \log\rho(z_*,n+s,p)
 &=\sum_{k=0}^{n-1}j(F^kz_*)+\log\rho(F^nz_*,s,p),\\
 \log\rho(z_*,-n+s,p)
 &=-\sum_{k=-n}^{-1}j(F^kz_*)+\log\rho(F^{-n}z_*,s,p).
\end{align*}
The last terms are uniformly bounded on the fundamental strip.
Taking Ces\`aro means gives, uniformly in $p$,
\[
 \lim_{t\to+\infty}\frac{P(t,p)}{|t|}
 =-\frac{j(p_+)}q<0,\qquad
 \lim_{t\to-\infty}\frac{P(t,p)}{|t|}
 =\frac{j(p_-)}q<0 .
\]
In particular all superlevel sets are compact in $L$ and $P$ attains a
global maximum. Changing the metric adds a bounded function to $P$,
since the ratio of two normal volume densities is global on $M$.

The flow $\Phi$ is complete as the restriction of the flow of a smooth
tangent field on the closed manifold $M$. Choose a regular value
$u<\max P$ by Sard's theorem and take the component $D$ of $\{P\geq u\}$
containing a chosen maximum. Along trajectories,
\[
 \frac{d}{d\tau}P(\Phi_\tau x)=|X(\Phi_\tau x)|_b^2 .
\]
This derivative is positive on the boundary of $D$. Monotonicity and
continuity of trajectories give $\Phi_\tau(D)\subset\operatorname{int}_L D$
for every $\tau>0$. Hence
\[
 K=\bigcap_{\tau\geq0}\Phi_\tau(D)
\]
is a nonempty compact connected subset of $\operatorname{int}_L D$
by nesting. Shifting the time parameter shows $\Phi_s(K)=K$ for
every $s\in\R$. Every open neighborhood of $K$ in $L$ contains
$\Phi_\tau(D)$ for all sufficiently large $\tau$, since otherwise the
nested compact sets would meet its closed complement in a common point.
This proves uniform attraction on $D$. The forward invariant open sets
$\Phi_\tau(\operatorname{int}_L D)$ also give Lyapunov stability.
The construction allows other critical points to accumulate at the
maximum. The same derivative identity excludes nonconstant periodic
trajectories in $L$.

Attraction here is intrinsic to $L$. Rational points of the torus are
periodic for $A$, which permutes the points of each fixed denominator.
Conjugacy therefore gives a dense union of compact leaves in $M$.
Each of these leaves is disjoint from $K$ and has positive ambient
distance from it. Thus $K$ attracts no ambient neighborhood.

\subsection{Attracting equilibria}

At a maximum $x_0$ of $P$ the leafwise Hessian is negative semidefinite.
Since $X(x_0)=0$, for every smooth positive density $\nu$ on $L$ we have
\[
 \operatorname{div}_{\nu}X(x_0)
 =\operatorname{tr}_b\operatorname{Hess}_L P(x_0)\leq 0.
\]
Thus even on this one noncompact leaf no choice of metric and density
can give strictly positive divergence everywhere.

Choose a smooth function $\psi$ on $M$ equal near $x_0$ to the sum of
squares of centered local coordinates, using a cutoff within the chart.
Keeping $b$ and the orthogonal complement of $T\F$ fixed, replace $G$
by $e^{2\varepsilon\psi}G$. The new potential is $P-\varepsilon\psi$.
For every $\varepsilon>0$ its leafwise differential vanishes at $x_0$
and its leafwise Hessian there is negative definite. The linearization
of its gradient has strictly negative eigenvalues. As $\varepsilon$
decreases to zero the metrics converge smoothly to the given one.
The field depends smoothly on the metric and its first derivatives,
so a small $C^2$ change of metric induces a small $C^1$ change of
field on a compact plaque neighborhood of $x_0$. The implicit
function theorem gives persistence of the sink in that plaque.
This proves openness and density for each $L$. The space of smooth
metrics is open in the Fr\'echet space of smooth symmetric two-tensors,
so the simultaneous assertion follows by Baire's theorem.

The last assertion of Theorem~\ref{th:counter} also follows from
\cite[Theorem~1]{KuosaI}, since \eqref{eq:field} is the average of
the normal length contraction vectors over an orthonormal frame.
Here the suspension gives a direct construction. Choose a smooth
$\chi\colon[0,1]\to[0,1]$ equal to zero on $[0,1/3]$, equal to one on
$[2/3,1]$, and with positive derivative on $(1/3,2/3)$. Prescribe
\[
 \rho_0(z,t,p)=\exp\bigl(\chi(t)j(z)\bigr),\qquad 0\leq t\leq 1.
\]
The constant collars, with values $1$ and $J(z)$, make
$\rho_0|dz|$ a smooth normal density across the seam. Starting with
any normal metric of density $\rho_1|dz|$, multiply that metric by the
global factor $(\rho_0/\rho_1)^{2/q}$. The local potential is now
$-\chi(t)j(z)/q$ up to a plaque constant. On the transition interval
it is strictly monotone in $t$ or constant on the plaque. On the
collars it is leafwise constant. Thus every zero is accumulated by
other zeros on its own leaf, including at the ends of the transition
interval and when $d=1$. No equilibrium attracts a leaf neighborhood.
This completes the proof of Theorem~\ref{th:counter}.

\end{document}